\documentclass[11pt]{article}
\usepackage[a4paper,margin=27mm]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}

\newcommand{\eps}{\varepsilon}
\newcommand{\tr}{\operatorname{Tr}}
\newcommand{\ph}{\operatorname{ph}}
\title{Sharp noisy recognition of a conditional quantum bath at minimum echo depth}
\author{Lin Tao\\\small Independent Researcher, Shanghai, China\\\texttt{lintao\_mailbox@163.com}}
\date{}
\begin{document}
\maketitle
\begin{abstract}
For a calibrated finite-dimensional conditional qubit--bath Hamiltonian, we determine the minimum independent-dwell echo depth and the sharp deterministic noisy recovery rate of the bath Hamiltonian modulo its true diagonal gauge. Both ordered simple spectra are fixed and known, with distinct cross gaps, and the bath is freshly maximally mixed. In dimension $d\ge3$, $\max(2,\lfloor d/2\rfloor)$ dwells are necessary and sufficient; at this depth the worst-case gauge error is exactly of order $\delta^{1/d}$, with no positive entry-amplitude floor. A weighted reduction of actual unitary cycle products controls vanishing supports; an unnormalized row-orthogonality identity resolves the exceptional odd-dimensional boundary. A ring-flux family gives the matching lower bound uniformly over arbitrary positive dwell durations at any fixed depth. For $d=2$ passive observations suffice with square-root precision.
\end{abstract}

\section{Physical model and statement}
Let $A=\operatorname{diag}(\alpha_1,\ldots,\alpha_d)$ and $B=U\Lambda U^*$, $\Lambda=\operatorname{diag}(\beta_1,\ldots,\beta_d)$, with $U\in U(d)$. Both ordered simple real spectra are calibrated and all $d^2$ gaps $\omega_{ij}=\beta_j-\alpha_i$ are distinct. The physical Hamiltonian is $|0\rangle\langle0|\otimes A+|1\rangle\langle1|\otimes B$, with a fresh bath $I/d$ for each experiment. The calibrated complex coherence of a qubit after $m$ positive independent dwells, separated by $X$ pulses and corrected terminal labeling, is
\begin{equation}
 E_U^{(m)}(t_1,\ldots,t_m)=d^{-1}\tr(K_m\cdots K_1 J_1^*\cdots J_m^*),\label{eq:coherence}
\end{equation}
where $K_l=e^{-it_l A}$ for odd $l$, $e^{-it_l B}$ for even $l$, and $J_l$ the opposite. Passive observation is $m=1$. The gauge on $B$ is conjugation by a diagonal unitary, since $A$ and all labels are fixed. In eigenvector coordinates it is precisely independent row and column phases. The loss is $D(B,B')=\min_{D_0\ {\rm diagonal\ unitary}}\|B-D_0B'D_0^*\|_F$. We assume deterministic per-sample absolute complex error at most $\delta$; no common support or nonzero amplitude floor is stipulated.
\begin{theorem}\label{thm:main}
Put $M_d=\max(2,\lfloor d/2\rfloor)$ for $d\ge3$ and $M_2=1$. For every fixed allowed pair of spectra, a finite predetermined positive tag menu of depth at most $M_d$ has uniform worst-case recovery error $\Theta(\delta^{1/d})$ as $\delta\downarrow0$ on the entire unitary orbit. At smaller depth than $M_d$, exact data cannot identify every orbit. The $\Omega(\delta^{1/d})$ lower bound holds even for all positive durations and adaptive choices at any fixed maximum depth. Constants may depend on spectra, dimension and, for the lower comparison of larger depths, that fixed depth. No optimal sample-number claim is made.
\end{theorem}
The focus is quantitative identification at minimum depth, rather than merely distinguishing generic full-support matrices. Conditional qubit noise spectroscopy is established in \cite{wang}; gain-graph switching and unitary phase equivalence are established in \cite{cav,tadej}. The depth restriction and uniform vanishing-support modulus below are essential to the statement.

\section{Actual observations and an anchored gauge}
Expand \eqref{eq:coherence} into the rank-one spectral projectors. The cyclic product alternates $A$ and $B$ projectors even at the two joins, and each time variable occurs once in each spectrum with opposite sign. Thus the $l$th frequency is $\omega_{ij}$ for odd $l$ and $-\omega_{ij}$ for even $l$. After a fixed reordering of row and column labels the coefficient times $d$ is the genuine alternating closed-walk product
\begin{equation}
 W_U(C)=\prod_{j=1}^{m} U_{r_j c_j}\overline{U_{r_{j+1}c_j}},\quad r_{m+1}=r_1 .\label{eq:walk}
\end{equation}
The reordering is a bijection on all independent projection labels: each factor contributes its own label in the cyclic order. This includes repetitions, zeros and backtracks. In particular passive coefficients are $|U_{ij}|^2$.
Choose a fixed $h>0$ with $h(\max\omega-\min\omega)<2\pi$. The positive tags $h,2h,\ldots,d^2h$ give an invertible Vandermonde matrix in $e^{ih\omega_{ij}}$ (and its conjugate). Use its tensor products for each $m\le M_d$. There are $\sum_{m=1}^{M_d}d^{2m}$ samples. For a pair with maximum data discrepancy $\Delta_{\rm data}$, fixed linear inversion gives $\eps=C_0\Delta_{\rm data}$ such that
\begin{equation}
 \big||U_{ij}|^2-|V_{ij}|^2\big|\le\eps,\qquad
 |W_U(C)-W_V(C)|\le\eps\quad(m\le M_d).\label{eq:data}
\end{equation}
This is not a phase oracle. Unlike unknown-node Prony conditioning \cite{prony}, all nodes here are fixed by the calibrated spectra.

The determinant expansion provides a matching permutation of $U$ with product at least $1/d!$, so each entry is at least $a_d=1/d!$ in magnitude. The same entries of $V$ are bounded below by $a_d/2$ for small $\eps$. Relabel these columns temporarily in both matrices, and use column phases to make the anchors $U_{ii},V_{ii}$ positive. Undo the relabeling at the end; it is not a physical permutation gauge. Residual phases act on off-diagonal entries as $U_{ij}\mapsto\lambda_i\overline{\lambda_j}U_{ij}$.

Set $r=C_d\eps^{1/d}<1$ with a fixed sufficiently large constant to be chosen. Keep directed off-diagonal edges of weight $|U_{ij}|\ge r$ on the $d$ matched vertices; their $V$ entries are nonzero by \eqref{eq:data}. Other entries differ by $O(r)$, and every magnitude differs by at most $\sqrt\eps$. Choose a spanning forest of the unoriented multigraph of kept edges, allowing oppositely oriented parallel edges. Gauge $V$ so its forest-edge phases match $U$; anchors stay positive. Each nonforest chord of weight $w\ge r$ makes a simple cycle with its forest path, with at most $d$ off-diagonal steps. Lift a directed step to row $i$ to column $j$ (or its reverse); insert the matched anchor at each vertex if its arrival and departure copies differ. The lift is a simple alternating cycle of at most $2d$ edges: the underlying matched vertices are visited only once, and each of their row and column copies used at most once. Its product $P_0=|W_U(C_0)|$ satisfies
\begin{equation}
 P_0\ge a_d^d w r^{d-1}\ge a_d^d r^d.\label{eq:P0}
\end{equation}
Every lifted $V$ factor is nonzero. Its phase discrepancy equals exactly the chord phase discrepancy up to conjugation, because the forest phases and inserted anchors agree. It suffices to prove
\begin{equation}
 |\ph W_U(C_0)-\ph W_V(C_0)|\le C'_d\eps/P_0,\qquad \ph z=z/|z|.\label{eq:goal}
\end{equation}
Multiplying this by $w$ will cancel the chord weight. We prove \eqref{eq:goal} using only the measured depths in \eqref{eq:data}.

\section{Weighted shortening of cycles}
Consider a simple alternating cycle with $\ell$ rows and $\ell$ columns, all $U$ factors nonzero. Write
\[
 q_j(T;c)=T_{r_j c}\overline{T_{r_{j+1}c}},\qquad
 p_j=|q_j(U;c_j)|,\qquad P=\prod_j p_j>0.
\]
All magnitudes are at most one. Call a transition good if $p_j\ge\sqrt P/2$. At most one is bad, since two smaller factors would give $P<P/4$. For every good $j$, actual row orthogonality gives an alternate column $b_j\ne c_j$ with
\[
 p'_j=|q_j(U;b_j)|\ge p_j/(d-1).
\]
Indeed the sum of the row-pair products over columns is zero. Thus the comparing square has product magnitude $p_jp'_j\ge P/[4(d-1)]$, and each introduced entry has magnitude at least $\sqrt P/[2(d-1)]$.

If some good alternate is a cycle column, replace that transition; if two good alternates coincide outside the cycle, replace both. The resulting alternating walk has precisely one repeated column, at which it splits into two shorter simple cycles (a two-edge backtrack is allowed). The products multiply exactly, with inherited orientation, also for complex entries. The replacement multiplies the magnitude by at least $(d-1)^{-2}$; since every factor is at most one, each child has product at least $P/(d-1)^2$. The original phase equals the product of the children and the comparing square phases or their inverses. The construction works whenever $\ell-1>d-\ell$, by counting the good alternates against the outside columns. If all transitions are good it works already when $\ell>d-\ell$.

Iterate in cycles longer than $\lceil d/2\rceil$ (and longer than two). The number of splits is at most $d-1$ because the sum of child row lengths equals the parent length; the recursion depth is at most $d$. Thus every product in the recursion is at least $(d-1)^{-2d}P_0$, up to fixed dimensional square factors. Every introduced entry is at least $c(d)\sqrt{P_0}$, so \eqref{eq:P0} and large fixed $C_d$ make its squared magnitude $\ge4\eps$. Its $V$ counterpart is nonzero. For measured nonzero factors use
\[
 |\ph x-\ph y|\le 2|x-y|/|x|.
\]
Products of unit phases accumulate additive errors, as do their inverses. For even $d$ and $d=3$ all resulting leaves are measured at $M_d$. This proves \eqref{eq:goal} in these cases. For odd $d=2M+1\ge5$ there can be leaves of length $2(M+1)$; all other leaves and squares are measured. We now handle precisely those borderline leaves without increasing depth.

\section{The odd boundary: unnormalized cancellation}
Let $\ell=M+1$ and let $P$ be a borderline leaf product, so $P\ge c(d)P_0$. If a good alternate is internal or two good alternates coincide, the preceding split has children with row lengths at most $M$ and finishes the comparison. Otherwise exactly one transition $b$ is bad, and all $M$ other alternates are distinct exterior columns: they exhaust the exterior set. The original factors in $V$ are nonzero by the inherited recursion.

For an alternate $c\ne c_b$ of the bad row pair put $p_{b,c}=|q_b(U;c)|$. If any satisfies $p_b p_{b,c}\ge P$, the bad square is measurable and has product at least $P$, and $p_{b,c}\ge P/p_b>2\sqrt P$ makes its new entries nonzero in $V$. An internal $c$ creates a short split directly. An exterior $c$ belongs to a unique good $j$; replacing both $b,j$ by it creates the split, with child products at least $P/(d-1)$. The measured squares and short children then give the desired phase comparison. This includes equality. Thus it remains only that
\begin{equation}
 p_{b,c}<P/p_b\quad\text{for every }c\ne c_b.\label{eq:tiny}
\end{equation}
Here the bad alternate may be zero in $U$ or $V$, and normalized bad-square comparison is not safe.

For either true matrix $T=U,V$, row orthogonality multiplied by the other original transition products gives the polynomial identity
\begin{equation}
 W_T(C)=-\sum_{c\ne c_b}W_T(C_b(c)),\label{eq:row}
\end{equation}
where only transition $b$ is replaced by $c$. For internal $c$, the repeated-column split gives a product of two measured shorter walks (also at zeros), so its absolute difference is at most $2\eps$ by \eqref{eq:data} and factor magnitudes at most one.

For exterior $c$, let $j$ be the good transition whose chosen alternate column is $c$. Put $q=q_j(U;c_j)$, $q'=q_j(U;c)$, and tildes for $V$. The ratio $R_U=q/q'$ is determined algebraically by the measured square $S=q\overline{q'}$ and the passive product $Y=|q'|^2$. We have $Y\ge p_j^2/(d-1)^2\ge P/[4(d-1)^2]\ge4\eps$ for large fixed $C_d$; the latter uses \eqref{eq:P0} and finite recursion. Thus $|Y-\widetilde Y|\le2\eps$ implies $\widetilde Y\ge Y/2$, and $R_V=\widetilde q/\widetilde q'$ is defined. Since $|R_U|\le d-1$, $|S-\widetilde S|\le\eps$, subtraction of the ratios yields
\begin{equation}
 |R_U-R_V|\le C(d)\eps/Y,\quad |R_V|\le C(d).\label{eq:ratio}
\end{equation}
Let $Z_T$ be the double replacement walk product with transitions $b,j$ both replaced by $c$. It splits into two shorter measured walks, so $|Z_U-Z_V|\le2\eps$. Exactly $W_T(C_b(c))=R_T Z_T$, including zero bad factors. Using \eqref{eq:ratio} on the true $U$ double product gives
\begin{align*}
 |W_U(C_b(c))-W_V(C_b(c))|
 &\le |R_V|\,|Z_U-Z_V|+|R_U-R_V|\,|Z_U|,\\
 |Z_U|&=P\frac{p_{b,c}}{p_b}\frac{p'_j}{p_j},\\
 |R_U-R_V|\,|Z_U|
 &\le C(d)\eps\frac{Pp_{b,c}}{p_b p_jp'_j}
 \le C(d)\eps\frac{(P/p_b)^2}{p_jp'_j}
 \le C'(d)\eps .
\end{align*}
The penultimate bound is \eqref{eq:tiny}; the last uses $P/p_b\le p_j$ and $p'_j\ge p_j/(d-1)$. No measured ratio divides by a bad-pair entry. Summing \eqref{eq:row} proves $|W_U(C)-W_V(C)|\le C(d)\eps$, hence the phase discrepancy is at most $C(d)\eps/P$. All subloops here are strictly shorter than $\ell$, so no new long recursion is required. Substituting this bound into the preceding finite phase factorization establishes \eqref{eq:goal} in every dimension $d\ge3$.

\section{Upper bound and exact depth necessity}
Tree and anchor entry errors are bounded by $\sqrt\eps$; the discarded entries by $O(r)$. Each chord error is at most
\[
 \sqrt\eps + C(d)w\eps/P_0
 \le \sqrt\eps+C'(d)\eps/r^{d-1}=O_d(\eps^{1/d}).
\]
Taking the Frobenius norm gives $\min_{D_0,C}\|U-D_0VC\|_F=O_d(\eps^{1/d})$ for diagonal phases. Since
$\|U\Lambda U^*-D_0V\Lambda V^*D_0^*\|_F\le2\|\Lambda\|_{\rm op}\|U-D_0VC\|_F$,
this gives the desired physical gauge comparison. At exact data take $\eps\downarrow0$; compactness provides a minimum residual fit and any two compatible worlds have data discrepancy at most $2\delta$. For $d=2$ passive probabilities determine the diagonals of $B$ linearly, and the fixed determinant fixes $|B_{12}|^2=B_{11}B_{22}-\det B$. Aligning the one off-diagonal phase and taking square roots gives $O(\sqrt\delta)$, including diagonal endpoints.

To show the depth is necessary for $d\ge6$, put $m=\lfloor d/2\rfloor$. On $2m$ dimensions form a block unitary by using $h_\pm=(1,\pm1)^T/\sqrt2$ and setting
\[
 U_{a,a}=h_+h_+^*,\qquad U_{a,a+1}=z_a h_-h_-^*,\quad z_0=e^{i\theta},\;z_a=1\ (a\ne0),
\]
with cyclic blocks and all other blocks zero. This maps each input-block $h_+$ to the same row block and $h_-$ to the preceding row block with phase $z$, so is exactly unitary. Append an isolated unit entry in odd dimension. Supported walks project onto the macro bipartite circle of length $2m$; conservation forces their net edge traversals to be a common signed winding. A nonzero winding uses at least $2m$ steps. The only $\theta$ dependence is the winding phase on the distinguished macro edge; all unsupported products vanish. Hence all data at $m-1$ or fewer dwells agree identically for all $\theta$. A microscopic cycle selecting one row and column per block winds once, with product magnitude $2^{-2m}$ and phase $e^{\pm i\theta}$, so distinct phases are inequivalent under diagonal row/column gauge; their physical $B$ gauge distance is positive by compactness and simple labeled $\beta$. This works for the actual given spectra, not chosen degeneracies.
For $d=3,4,5$, the three-dimensional Fourier unitary $(e^{2\pi i ij/3}/\sqrt3)_{i,j=0}^2$ and its conjugate, padded by identity if needed, have equal passive moduli but different labeled square phase. Thus one dwell fails, while two suffice. For $d=2$ the passive upper already established sufficiency; no zero-depth identification on a nontrivial fixed-spectrum orbit is possible. These explicit aliases also apply to adaptive tags at insufficient depth.

\section{Sharp noisy lower for all fixed depths}
For $d\ge3$ take an actual skew-Hermitian matrix $X_\theta$ on the simple $d$-vertex ring: oriented entries $i\to i+1$ equal one except $d\to1=e^{i\theta}$, reverse entries negative conjugates, other entries zero. For a small world parameter $s>0$ set $U_\theta(s)=e^{sX_\theta}$ and $B_\theta(s)=U_\theta(s)\Lambda U_\theta(s)^*$. Compare $\theta=0$ and $\pi/2$. The gauge-invariant product $\prod_i B_{i,i+1}$ (cyclic) has leading term
\[
 s^d e^{i\theta}\prod_i(\beta_{i+1}-\beta_i),
\]
nonzero by simplicity. Each of the ring entries is $O(s)$, even after diagonal gauge, so telescoping the product difference proves $D(B_0(s),B_{\pi/2}(s))\ge c s$.

For every walk coefficient \eqref{eq:walk}, expand each entry of $e^{sX_\theta}$ or its conjugate in its exponential power series. A degree-$n$ monomial is a collection of ring paths with total $n$ edge traversals. Reverse conjugate paths for signed phase counting; skew-Hermitian signs are independent of $\theta$. The alternating bipartite walk has equal incoming/outgoing incidence, also after identifying row and column copies, so the net signed flow on the ring is conserved. All signed edge counts are equal integers, and a nonzero winding requires at least $d$ traversals. For $n<d$ the monomial is therefore independent of $\theta$. The series remainder in each $2m$-factor product is $O_m(s^d)$ since $\|X_\theta\|\le2$ and the coefficient norms are bounded by $(4m)^n/n!$. There are only $d^{2m}$ coefficients and each time-frequency factor has modulus one. Hence the actual record discrepancy is $O_{d,M}(s^d)$ uniformly in all positive dwell times at any fixed maximum $M$. This uses exact unitary matrices, not a formal perturbation of a free coefficient.

For $d=2$, compare the diagonal world with a real unitary rotation of angle $s$. The off-diagonal magnitude is $|\beta_2-\beta_1||\sin s\cos s|$ and hence the separation is $\Omega(s)$. Conjugating by $\operatorname{diag}(-1,1)$ reverses $s$, so the physical record is even in $s$ and its discrepancy $O_M(s^2)$ by the same analytic bound. In each dimension choose $s$ a sufficiently small constant times $\delta^{1/d}$. The midpoint of the two entire record functions is an admissible deterministic common error transcript, even for adaptive durations or private seeds. Triangle inequality yields worst-case risk at least half the separation. This completes Theorem~\ref{thm:main}.

\section{Scope and reproducibility}
The result is conditional on fixed known ordered spectra with distinct cross gaps, calibrated complex coherence, independently variable positive dwells, and fresh bath $I/d$. It does not address unknown calibrations or bath states, equal-dwell-only menus, arbitrary pulse axes, depth increasing with precision, optimal sample count, shot statistics, or hardware. The weighted proof controls actual near-zero matrix entries rather than assuming a support floor. The lower has fixed physical spectra and true all-time coherence, and the finite-depth alias is exact rather than the noise-induced ambiguity. The source includes exact algebraic diagnostic programs for the main combinatorics and finite examples; the analytic proofs establish the continuum claims.

\paragraph{Acknowledgment.}
OpenAI ChatGPT assisted mathematical research, proofreading and computational verification in preparing this manuscript. The author is responsible for its mathematical statements and limitations.

\end{document}